\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\inc}{\mathrm{inc}}
\newcommand{\beh}{\mathrm{beh}}
\newcommand{\sw}{\mathrm{sw}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\eps}{\varepsilon}
\title{Deterministic list update with paid exchanges:\\ a competitive ratio below 4 for every integer swap cost}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In the list update problem a list of items receives requests one after the other. A request to the item at position $\ell$ costs $\ell$, and the list may then be rearranged. In the paid exchange model $P^d$ every swap of two neighbouring items costs $d$, also for the requested item. For large $d$ the previous best bound for deterministic online algorithms was a competitive ratio of $(5+\sqrt{17})/2\approx4.5616$, and no deterministic algorithm has a ratio below 3. For integers $d$ and a fixed set of items we prove the following.

For every $d\ge2$ there is a deterministic algorithm with ratio at most $3.9170$. For $d=1$ a ratio of $3.3904$ was known.

For every $d\ge13$ the ratio is at most $3.8111+1.5883/d$, and at most $3.8111$ if $d$ is divisible by 8.

For $d=2,3,4$ the ratio is at most $3.3721$, $3.4631$ and $3.5037$, and for $5\le d\le14$ our bounds lie between $3.5106$ and $3.7831$.

In the algorithm for large $d$ each item counts its own requests, puts a marker at the front of the list after about $d/2$ of them and jumps to the marker or to the front after about $3d/2$. The proofs use potentials that are sums over pairs of items. Their finitely many inequalities are checked by computer in exact arithmetic.
\end{abstract}

\section{Introduction}

A linear list is searched from the front, so items that are requested often should stand near the front. The list update problem asks how to rearrange the list without knowing the future requests. The cost of an online algorithm is compared with the cost $\OPT$ of an optimal plan that knows all requests in advance. An algorithm has competitive ratio $R$ if for every list length $n$ there is a constant $B$ such that its cost is at most $R\cdot\OPT+B$ on every request sequence.

If the requested item may move forward for free, moving it to the front has ratio 2 \cite{sleator}. In the paid exchange model $P^d$ there are no free moves, and each swap of two neighbouring items costs $d\ge1$ \cite{reingold}. For large $d$ a move is expensive compared with an access, and an algorithm has to wait before it moves an item.

For deterministic algorithms a ratio of 5 for all $d$ is mentioned in \cite{reingold}, together with the lower bound 3 for every $d$ and the question of a better upper bound. The algorithm Counter with an integer parameter $l\ge1$ moves an item to the front at every $l$-th request to it. Its ratio is at most $\max\{3+2l/d,\,2+2d/l\}$ \cite[Theorem 19]{aw}, which gives $(5+\sqrt{17})/2\approx4.5616$ for $d\to\infty$. This is named as the best deterministic ratio in \cite{aj}, where the randomized case is treated. For $d=1$ a ratio of $(23+\sqrt{17})/8\approx3.3904$ was shown in \cite{esa}.

\begin{theorem}\label{small}
For $2\le d\le14$ there are deterministic online algorithms for $P^d$ on a fixed set of items with the competitive ratios of Table \ref{tab}.
\end{theorem}

\begin{theorem}\label{large}
For every integer $d\ge13$ and every $n$ there is a deterministic online algorithm for $P^d$ with cost at most $\rho(d)\cdot\OPT$ on every request sequence, where
\[\rho(d)=\begin{cases}3.81107&\text{if $8$ divides $d$,}\\ 3.81107+1.58821/d&\text{otherwise.}\end{cases}\]
\end{theorem}

The largest value of Theorem \ref{small} is $3.7831$, and $\rho(d)\le\rho(15)<3.9170$ for $d\ge15$. So the ratio is at most $3.9170$ for every integer $d\ge2$. With the bound of \cite{esa} for $d=1$ it is below 4 for every integer $d\ge1$. The algorithm and the optimal plan start with the same list. The ratios are not claimed to be optimal.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rll@{\qquad\qquad}rll@{}}
\toprule
$d$ & ratio & previous best bound & $d$ & ratio & previous best bound\\
\midrule
2 & 3.3721 & 5      & 9  & 3.6942 & 4.5715\\
3 & 3.4631 & 5      & 10 & 3.7194 & 4.6\\
4 & 3.5037 & 4.6667 & 11 & 3.7405 & 4.6364\\
5 & 3.5106 & 4.6    & 12 & 3.7565 & 4.6667\\
6 & 3.5610 & 4.6667 & 13 & 3.7710 & 4.6\\
7 & 3.6181 & 4.7143 & 14 & 3.7831 & 4.5715\\
8 & 3.6609 & 4.6667 &    &        & \\
\bottomrule
\end{tabular}
\caption{Ratios of Theorem \ref{small}; each is the exact number $R$ of the certificate. The previous bounds are implied by \cite[Theorem 19]{aw}: the least value of $\max\{3+2l/d,2+2d/l\}$ over the integers $l\ge1$, rounded up. They are proved upper bounds; the true ratio of Counter may be smaller.}
\label{tab}
\end{table}

\paragraph{Method.} The cost of an algorithm and a lower bound on $\OPT$ are sums over pairs of items. For one pair there is a randomized rule whose probabilities depend only on what the requested item remembers. Its expected cost plus the expected change of a potential is at most $R$ times the growth of the optimum of the pair. The probabilities are the same for all pairs that contain the requested item, so the inequalities can be added, and one of the finitely many actions does at least as well as the mean. This action is chosen, and the algorithm is deterministic. For Theorem \ref{large} time is scaled so that $d$ requests to an item are one unit. The potential is then piecewise linear, and two finite certificates cover all $d\ge13$.

\section{Pairs of items}\label{pairs}

We charge $\ell-1$ for a request at position $\ell$. If a request costs $\ell$ instead, the cost of every plan grows by the number of requests, and an upper bound with a ratio $R\ge1$ stays true. The algorithm rearranges the list after an access; this can also be read as a rearrangement just before the next access.

A request to $z$ costs 1 for each pair $\{z,y\}$ with $y$ ahead of $z$, and a swap changes the order of exactly one pair. So the cost of every plan is a sum over pairs. For a pair $\{x,y\}$ let $W(x)$ be the least cost of serving the requests to the pair made so far on the two-item list, ending with $x$ ahead, and let $W(y)$ be defined in the same way. If $x$ is ahead at the start, then $W(x)=0$ and $W(y)=d$ at the start. Let $e=W(y)-W(x)$, an integer in $[-d,d]$.

\begin{lemma}\label{wf}
A request to $x$ changes $e$ to $\min(e+1,d)$ and raises $\min(W(x),W(y))$ by $\inc=1$ if $e<0$ and by $\inc=0$ otherwise. For a request to $y$ the same holds with $-e$ in the place of $e$. The sum of $\min(W(x),W(y))$ over all pairs is at most $\OPT$.
\end{lemma}
\begin{proof}
A request to $x$ adds 1 to $W(y)$, and then $W(y)$ is lowered to $W(x)+d$ if it is larger. The value $W(x)$ does not change, because $W(x)\le W(y)+d$ held before. This gives the first two statements. An optimal plan for the list, restricted to a pair, serves the requests to this pair, and the costs of the restrictions add up to its cost.
\end{proof}

\begin{definition}\label{rule}
Every item has a finite number of markers. The items and the markers stand in one common order. Markers cost nothing. Every item has a mark from a finite set, or an age. An \emph{action} for $z$ puts $z$ and its markers at places where $z$ or one of its markers stood before, or at the front, which means ahead of all items and all markers. It may add or remove markers of $z$, and it changes the mark or the age of $z$. The set of possible actions, with positive weights of sum 1, depends only on the mark or the age of $z$ before the request.
\end{definition}

The \emph{state} of a pair consists of the common order of its two items and their markers, its value $e$ and the two marks or ages. Objects of one item with nothing of the other item between them are regarded as being at the same place. An action for $z$ changes only objects of $z$, and the front of the whole list is the front for every pair. So the action acts on each pair $\{z,y\}$ as it would act on the two-item list, and it does not change pairs without $z$.

For a request to $z$ and a pair $\{z,y\}$ in state $s$ let $\beh=1$ if $y$ is ahead of $z$ before the request and $\beh=0$ otherwise. For an action $a$ let $\sw_a=1$ if $a$ exchanges the order of $z$ and $y$ and $\sw_a=0$ otherwise, and let $s_a$ be the state after the request and the action.

\begin{lemma}\label{lift}
Let $\Psi$ be a function on the states of a pair with $\Psi\ge-C$ for a constant $C$. Suppose that for every request and every reachable state
\begin{equation}\label{star}
\beh+\sum_a p_a\bigl(d\,\sw_a+\Psi(s_a)\bigr)-\Psi(s)\le R\cdot\inc ,
\end{equation}
where $p_a$ are the weights. Consider the deterministic algorithm that on a request to $z$ takes a possible action with the least value of $\sum_{y\ne z}(d\,\sw_a+\Psi(s_a))$. Its cost is at most $R\cdot\OPT+\binom n2(\Psi_0+C)$, where $\Psi_0$ is the value of $\Psi$ at the start.
\end{lemma}
\begin{proof}
The weights are the same for all $y$. Add \eqref{star} over $y\ne z$. The action taken does at least as well as the weighted mean, so
\[\sum_{y\ne z}\bigl(\beh+d\,\sw_a+\Psi(s_a)-\Psi(s)\bigr)\le R\sum_{y\ne z}\inc\]
holds for it. The first two terms add up to the cost of the algorithm for this request, because moving $z$ past $k$ items takes $k$ swaps. Pairs without $z$ do not change. Add over all requests and use Lemma \ref{wf}.
\end{proof}

\section{Small swap costs}

\begin{proof}[Proof of Theorem \ref{small}]
Every item has two markers and one of at most six marks: three marks for $d=2,3$ and six for $4\le d\le14$. At the start all marks are 0 and the markers of an item stand at the item. In each pair the item that is ahead at the start is called item 0. For each $d$ a file \texttt{cert\_d.json.gz}, with the number in the place of d, lists the actions, their weights and a function $\Psi$ on the reachable states, all rational. There are between $1524$ states for $d=2$ and $20880$ states for $d=14$. The program \texttt{check\_cert.py} generates the reachable states and checks \eqref{star} for both possible requests in each of them, with exact fractions; it also fixes the format of the files. These are $3048$ inequalities for $d=2$ and $41760$ for $d=14$. Lemma \ref{lift} gives the theorem.
\end{proof}

\section{All large swap costs}\label{timer}

\subsection{The algorithm}

Every item $x$ has an age, which is 0 at the start, and at times one marker. A request to $x$ adds $1/d$ to its age. If the age reaches or passes one of the values in Table \ref{act}, the actions listed there are possible after the request. A value $v$ is reached or passed in a request if the age is below $v$ before the request and at least $v$ after it. Since $1/d<1/8$, this happens for at most one value in a request. If it happens for none, nothing is done.

\begin{table}[ht]
\centering
\begin{tabular}{@{}cl@{}}
\toprule
age & possible actions and weights\\
\midrule
$4/8$ & marker to the front ($1$)\\
$5/8$ & nothing ($0.366$); marker to the front ($0.634$)\\
$6/8$ & nothing ($0.651$); marker to the front ($0.349$)\\
$12/8$ & nothing ($0.531$); marker to the front ($0.145$); item to its marker ($0.324$)\\
$13/8$ & item to its marker ($0.778$); item to the front ($0.222$)\\
\bottomrule
\end{tabular}
\caption{The actions for $d\ge13$. There is no marker before age $4/8$.}
\label{act}
\end{table}

When $x$ goes to its marker or to the front, the marker is removed, and the age in the row of Table \ref{act} in which this happens, $12/8$ or $13/8$, is subtracted from the age of $x$. The marker of an item is always ahead of the item. Among the possible actions the algorithm takes one as in Lemma \ref{lift}, with $\Psi=d\,\Phi$ and the function $\Phi$ below. The weights are used only in the proof.

\subsection{The potential}

Call the two items of a pair $0$ and $1$. Let $u=e/d\in[-1,1]$ with $e=W(1)-W(0)$, let $a_0,a_1$ be the ages and $k$ the common order of the items and the markers. The marker of an item is present from the node after the action at $4/8$ on, and $k$ runs over all orders with every marker ahead of its item. The age axis has the nodes $j/8$, $0\le j\le13$. Each of the ages $4/8,5/8,6/8,12/8$ is a double node, before and after the action. The node $13/8$ is only a node before the action, because the item always moves there. An age that is equal to one of these values and is not just being reached means the node after the action. The function $\Phi(k,\cdot)$ is given at the nodes, with $u\in\frac18\Z$. In between it is linear on every simplex of the triangulation cut out by the planes $x_i\in\frac18\Z$ and $x_i-x_j\in\frac18\Z$ in the coordinates
\[(x_1,x_2,x_3)=(u,a_0,-a_1).\]
Exchanging the two items maps these coordinates to $(-u,a_1,-a_0)$, which preserves the triangulation, and $\Phi$ is symmetric under this exchange. All slices $a_0=j/8$ carry the same planar triangulation.

Let $\beh_z=1$ if the other item is ahead of $z$, and $\beh_z=0$ otherwise. For numbers $R$ and $\eps\ge0$ consider the following conditions.
\begin{enumerate}[label=(\Roman*)]
\item On every simplex, $\partial_u\Phi+\partial_{a_0}\Phi+\beh_0\le R\cdot[u\le0]$ and $-\partial_u\Phi+\partial_{a_1}\Phi+\beh_1\le R\cdot[u\ge0]$, where a bracket is 1 if the condition holds on the whole simplex and 0 otherwise.
\item On $u=1$, $\partial_{a_0}\Phi+\beh_0\le0$ along every edge in direction $a_0$. On $u=-1$, $\partial_{a_1}\Phi+\beh_1\le0$ along every edge in direction $a_1$.
\item If the age of $z$ is at a node before an action, then for all nodes of $u$ and of the other age
\[\sum_ap_a\bigl((1+\eps)\sw_a+\Phi(\text{state after }a)\bigr)\le\Phi(\text{state before}).\]
\end{enumerate}
In (III) the state after $a$ has the new order. The age of $z$ is at the node after the action if $z$ stays where it is, and at the node 0 if $z$ goes to its marker or to the front. In (II) the derivative on each triangle of the face is the difference along one such edge, so (II) holds on the whole face.

\begin{lemma}\label{certs}
There are functions $\Phi\ge0$, equal to $0$ at the start (both ages $0$, $u=1$ and item $0$ ahead, or the mirrored state), that satisfy \textup{(I)--(III)} with the weights of Table \ref{act}, one for $\eps=0$ and $R=3.81107$, and one for $\eps=1/13$ and $R=3.93324$. Hence for every $\eps\in[0,1/13]$ there is one for $\eps$ and $R(\eps)=3.81107+1.58821\,\eps$.
\end{lemma}
\begin{proof}
The values of $8\cdot10^6\,\Phi$ at the nodes are integers. They are listed in the files \texttt{timer\_0.json} and \texttt{timer\_13.json}, with $12359$ values each. The program \texttt{check\_timer.py} fixes the numbering of the nodes and checks all conditions in integers. In each file these are $70464$ pairs of an order and a simplex for (I), $2066$ pairs of an order and an edge for (II), and $14314$ inequalities (III). For fixed weights the conditions are linear in $(\Phi,R,\eps)$. The convex combination with the factor $13\eps$ on the second function gives the last statement, since $13\,(3.93324-3.81107)=1.58821$.
\end{proof}

\subsection{One request}

Let $\eps=1/d$, or $\eps=0$ if $8$ divides $d$, and let $\Phi$ and $R=R(\eps)$ be as in Lemma \ref{certs}.

\begin{lemma}\label{onestep}
The function $\Psi=d\,\Phi$ satisfies \eqref{star} for every state that the algorithm can reach.
\end{lemma}
\begin{proof}
By symmetry let $0$ be the requested item. The number $e=du$ is an integer. Consider the path
\[s\mapsto(\min(u+s,1),\,a_0+s,\,a_1),\qquad0\le s\le1/d .\]
If $\inc=1$, then $e\le-1$ and the path stays in $u\le0$. If $\inc=0$, it stays in $u\ge0$. While the first coordinate is below 1, the path has the direction $(1,1,0)$ in $(u,a_0,a_1)$. At each of its points some closed simplex contains the next piece of the path. It can be chosen in the half $u\le0$ or $u\ge0$ in which the path stays and, if $a_1$ is at a double node, on the side after the action. By (I) the derivative of $\Phi$ along the path is at most $R\,\inc-\beh_0$. When the first coordinate is 1, this follows from (II), as $\inc=0$.

If no action age is reached, integration gives $d\,\Phi(\text{new})-d\,\Phi(\text{old})\le R\,\inc-\beh_0$, which is \eqref{star}.

Now let an action age be reached at $s=t$ with $0<t\le1/d$. Up to $s=t$ the potential grows by at most $t(R\,\inc-\beh_0)$. At $s=t$ we use (III). It holds for all real values of $u$ and $a_1$, because both sides are linear on the triangles of the slice, and these are the same for all nodes. After action $a$ we continue from the new state for the remaining length $1/d-t$. The growth there is at most $(1/d-t)(R\,\inc-\beh^a)$, where $\beh^a$ is the value of $\beh_0$ for the new order. The end point is the true new state, since an action changes only the order and the age, and neither has an influence on the change of $u$. With $\E$ for the weighted mean over the actions we obtain
\[d\,\E[\Phi(\text{new})]-d\,\Phi(\text{old})+(1+\eps)d\,\E[\sw]+dt\,\beh_0+(1-dt)\,\E[\beh^a]\le R\,\inc .\]
Item $0$ only moves forward, so $\beh_0-\E[\beh^a]=\E[\sw]$ and
\[\beh_0-dt\,\beh_0-(1-dt)\,\E[\beh^a]=(1-dt)\,\E[\sw]\le\eps d\,\E[\sw].\]
The last step holds because $1-dt<1=\eps d$ if $\eps=1/d$. If $8$ divides $d$, all ages that occur are multiples of $1/d$, so $t=1/d$ and the left side is 0. Adding the two displays gives \eqref{star}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{large}]
By Lemma \ref{onestep} we can apply Lemma \ref{lift} with $\Psi=d\,\Phi$. Here $C=0$ and $\Psi_0=0$ by Lemma \ref{certs}, and $R=\rho(d)$.
\end{proof}

\section{Scope}

The certificates and the programs that check them are at \begin{center}\url{https://github.com/ssenge/LAIF/tree/main/laif/list-update-swap-cost-d}.\end{center} They are in the folder \texttt{sim} there, and the commands \texttt{python check\_cert.py cert\_*.json.gz} and \texttt{python check\_timer.py timer\_0.json timer\_13.json} run the checks. The checking programs use only integers and exact fractions. Insertions, deletions and values of $d$ that are not integers are not covered.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}